\def\ptitle{Every non-word-representable graph contains an induced gluing of polygons}
\def\running{Polygon obstructions for word-representability}
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=26mm,top=27mm,bottom=27mm,headheight=15pt]{geometry}
\usepackage{xcolor,booktabs,fancyhdr,enumitem,tikz}
\definecolor{ink}{HTML}{142F40}
\definecolor{teal}{HTML}{006861}
\definecolor{muted}{HTML}{526571}
\usepackage[colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal]{hyperref}
\hypersetup{pdfauthor={Adam Henriksson},pdftitle={\ptitle}}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\sffamily\color{muted}\thepage}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\sect}[1]{\section[#1]{\color{ink}#1}}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=1.65em}
\newcommand{\opening}[1]{\thispagestyle{first}
\noindent{\sffamily\small\color{teal}Preprint\hfill First version 14 December 2026, revised 25 December 2026}\par
\vspace{2pt}{\color{teal}\hrule height .85pt}
\vspace{19pt}
{\noindent\LARGE\bfseries\color{ink}#1\par}\vspace{10pt}
{\noindent\large Adam Henriksson\par}\vspace{13pt}}
\renewenvironment{abstract}{\begin{list}{}{\setlength{\leftmargin}{0pt}\setlength{\rightmargin}{.8em}}\item[]\small\textbf{\color{teal}Abstract.}\enspace}{\end{list}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathcal F}
\newcommand{\pol}{\mathcal P}
\newcommand{\tors}{\mathrm{tors}}
\newcommand{\bd}{\partial}
\begin{document}
\opening{Every non-word-representable graph\\[2pt] contains an induced gluing of polygons}
\begin{abstract}
A graph is word-representable if there is a word containing all its vertices in which two different letters alternate exactly when the corresponding vertices are adjacent. Kitaev asked for a characterization of word-representable graphs by forbidden subgraphs. We show that a finite simple graph is word-representable if and only if it has no induced subgraph obtained by the following construction. We take triangles, chordless polygons and diamonds, give them positive integer weights and glue copies of them along oppositely directed sides. A list formed from the weights must have no partition into two parts of equal sum. We bound the number, lengths and weights of the polygons in terms of the number of vertices. This gives a finite procedure for generating the minimal forbidden induced subgraphs of any given order. We present a computer-assisted proof, verified in Lean. The results have not been independently reviewed.
\end{abstract}

\sect{The construction}
Two letters $x$ and $y$ alternate in a word if no two consecutive letters are equal after all letters other than $x$ and $y$ have been deleted. A graph $G$ is \emph{word-representable} if there is a word over its vertices in which every vertex occurs and two distinct vertices alternate exactly when they are adjacent. Deleting all occurrences of a vertex gives a word for the graph with that vertex deleted.

Kitaev \cite[Section~9]{survey} asked which subgraphs one has to forbid to obtain the word-representable graphs. The subgraphs have to be induced, since every graph is a subgraph of a complete graph, and listing the vertices once represents a complete graph. We describe the forbidden graphs without using words.

Take a finite list of polygons. Give each polygon $P_i$ a direction of traversal and a positive integer weight $m_i$. The table gives the adjacencies required among its corners and a number $r_i$. A diamond is a $K_4$ with one edge missing.

\begin{center}\small
\begin{tabular}{@{}llc@{}}
\toprule
Polygon & Induced graph on its corners & $r_i$\\
\midrule
Triangle & Triangle & $1$\\
$\ell$-gon, $\ell\ge4$ & Boundary cycle with no chords & $\ell-4$\\
Diamond perimeter & Four-cycle with one specified diagonal & $0$\\
\bottomrule
\end{tabular}
\end{center}

For each $i$ put $r_i$ copies of the number $m_i$ in a list $M$. Require that $M$ cannot be divided into two parts of equal sum. Thus a triangle contributes one entry, a hexagon two and a quadrilateral none.

Make $m_i$ copies of $P_i$, all traversed in the same direction, and identify corresponding corners. Pair all the sides, identifying the start of each side with the end of its partner. Further corners may be identified. Discard any result in which two corners of one polygon coincide or some pair is required to be both an edge and a nonedge. Take the resulting classes of corners as vertices and choose the remaining adjacencies arbitrarily. Let $\F$ be the family of graphs so obtained.

\begin{thm}\label{main}
A finite simple graph is word-representable if and only if it has no induced subgraph isomorphic to a member of $\F$. For a graph on $n\ge3$ vertices it suffices to use at most $2^n$ polygons before making copies, each of length at most $n$ and weight less than $(n^3+1)^{2^n}$.
\end{thm}

For example, one triangle of weight 2 and five diamonds of weight 1 give $M=\{2\}$. There are two copies of the triangle and one of each diamond, hence $2\cdot3+5\cdot4=26$ sides to be paired. Section~\ref{examples} shows how to pair them to get the wheel on six vertices.

To generate the possible lists $M$, start with any finite list of positive integers, possibly empty, and append a positive integer which is not the absolute value of a signed sum of the others. This is equivalent to the condition on $M$, since an equal partition would give just such a signed sum, and conversely. Group equal entries into packets. For a packet of $r$ entries equal to $m$ use a chordless $(r+4)$-gon of weight $m$. For a single entry one can also use a triangle. Quadrilaterals of either kind can be added with arbitrary positive weights.

\sect{Cycle imbalances}\label{orient}
Halld\'orsson, Kitaev and Pyatkin \cite{hkp} proved that a graph is word-representable if and only if it has a \emph{semi-transitive} orientation. This is an acyclic orientation in which the vertices of every directed path whose ends are adjacent form a clique. Its edges then all point forwards along the path.

Let $\pol$ consist of the triangles, chordless cycles of length at least four and perimeters of induced diamonds in $G$. On each eligible vertex set the perimeter is unique up to reversal and rotation. Choose one traversal of each perimeter. For an orientation $D$ and a traversed cycle $C$, let $s_D(C)$ be the number of edges pointing along the traversal minus the number pointing against it. Write $r_P$ for the entry in the last column of the table for $P\in\pol$.

\begin{lem}\label{local}
An orientation $D$ is semi-transitive if and only if $|s_D(P)|\le r_P$ for every $P\in\pol$.
\end{lem}
\begin{proof}
In an acyclic orientation every cycle has edges in both directions. If just one edge points backwards, the other edges form a directed path with adjacent ends. In a semi-transitive orientation the vertices then form a clique. Hence every cycle whose vertices do not form a clique has at least two edges in each direction \cite[Lemma~2]{kpt}. This gives the bounds.

Conversely, a shortest directed cycle has no chord, since either direction of a chord gives a shorter directed cycle. The triangle and chordless cycle tests exclude such a cycle. Fix a topological ordering of the vertices.

If semi-transitivity fails, choose a shortest cycle whose vertices do not form a clique and whose traversal has just one backward edge. Up to rotation, its vertices occur in increasing topological order, so any cyclic subsequence forming a cycle also has just one backward edge. A chordless cycle of this kind violates its bound. Otherwise, split the cycle along a chord $ab$. Each shorter cycle induces a clique by minimality. Two nonadjacent vertices $x,y$ of the original cycle must therefore lie on opposite open arcs between $a$ and $b$. The vertices $a,x,b,y$ in cyclic order induce a diamond with a single backward perimeter edge, contradicting its bound of zero. The same argument with a shortest cycle is used in \cite[Lemma~3]{planar}.
\end{proof}

\paragraph{Why the graphs in $\F$ are forbidden.}
Suppose a graph obtained by the construction has a semi-transitive orientation $D$. Since paired sides are traversed in opposite directions,
\[
 \sum_i m_i s_D(P_i)=0.
\]
Now $s_D(P_i)$ has the same parity as the length of $P_i$ and hence as $r_i$. By Lemma~\ref{local} it is a sum of $r_i$ signs, each $1$ or $-1$. For $r_i=0$ the sum is empty. Giving these signs to the $r_i$ entries $m_i$ in $M$ divides the list into two parts of equal sum, a contradiction. Since deleting a vertex preserves word-representability, this proves one direction of Theorem~\ref{main}.

\sect{Which imbalances can occur?}\label{real}
For two triangles traversed in opposite directions on their common edge, the imbalances add up to that of the four-cycle around them. Pretzel and Youngs \cite{py} characterized the possible imbalances on all cycles of a graph. Here we prescribe them only on $\pol$. For Theorem~\ref{main} we also need a bound on the coefficients of the equations.

Fix a reference direction on each edge. A traversed cycle $C$ gives a vector in $\Z^{E(G)}$ with entry $1$ or $-1$ on each of its edges according to the traversal, and zero elsewhere. For each $P\in\pol$ use the domain
\[
 I_P=\{-r_P,-r_P+2,\ldots,r_P\}.
\]
Write $[P]$ for a formal symbol and $P$ for the corresponding edge vector. The boundary of a formal sum $A=\sum_Q a_Q[Q]$ is the edge vector $\bd A=\sum_Q a_Q Q$. Its value on a tuple $t=(t_Q)$ is $A(t)=\sum_Q a_Qt_Q$.

Fix a spanning forest $F$. For each edge $e$ outside $F$ let $C_e$ be the fundamental cycle traversed along $e$ in its reference direction. Split $C_e$ recursively along chords, traversing each chord in opposite directions in the two pieces. This yields a formal signed sum $A_e$ of triangles and chordless cycles with $\bd A_e=C_e$. If a cycle of length $a$ splits into cycles of lengths $b,c$, then $(b-2)+(c-2)=a-2$. Each final piece has length at least three, so $A_e$ has at most $n-2$ terms, counted with multiplicity.

For a polygon $P$, write $P(e)$ for the signed entry on $e$. The formal sum
\begin{equation}\label{row}
 R_P=[P]-\sum_{e\notin F}P(e)A_e
\end{equation}
has zero boundary. Indeed, the boundary vanishes on edges outside $F$ and is a circulation, that is, the net flow at each vertex is zero. Deleting leaves shows that a circulation supported on a forest vanishes. The sum of the absolute values of the coefficients of $R_P$ is at most $1+n(n-2)=(n-1)^2$.

\begin{lem}\label{realize}
A tuple of integers $t_P\in I_P$ arises as the imbalances of a semi-transitive orientation if and only if $R_P(t)=0$ for every $P\in\pol$.
\end{lem}
\begin{proof}
The equations are necessary since imbalance is linear in the edge vector. Conversely, suppose the equations hold. We first assign an odd integer $b(u,v)$ to each reference edge $uv$ and set $b(v,u)=-b(u,v)$. On the reference directions of forest edges take $b=1$. For each $e\notin F$, choose its value so that the sum of $b$ along $C_e$ equals $A_e(t)$. All other edges of $C_e$ lie in $F$. Each $t_P$ has the parity of $|P|$ and each splitting chord occurs twice. Thus $A_e(t)$ has the parity of $|C_e|$. The forest path contributes $|C_e|-1$ odd terms, so the remaining value is odd.

Write $b(C)$ for the sum along a cycle. Since $\bd R_P=0$ and $R_P(t)=0$, we have $b(P)=\sum_{e\notin F}P(e)A_e(t)=t_P$. Every simple cycle satisfies $|b(C)|\le |C|-2$. This holds on triangles and chordless cycles, and addition across a chord preserves the bound by the length identity above.

Replace each edge by two opposite arcs and give arc $uv$ integer length $(1-b(u,v))/2$. On a simple cycle $C$ of at least three arcs the sum is $(|C|-b(C))/2\ge1$. Two opposite arcs have sum one. Add a source with zero-length arcs to all vertices and let $p(v)$ be the minimum path length from the source to $v$. These integers exist because deleting cycles reduces the search to finitely many simple paths. The inequalities $p(v)\le p(u)+(1-b(u,v))/2$ and $p(u)\le p(v)+(1+b(u,v))/2$ give
\[
 -1\le b(u,v)+2\bigl(p(v)-p(u)\bigr)\le 1.
\]
The adjusted value is odd and antisymmetric, so orient each edge in the direction in which it equals $1$. The adjustment telescopes on every cycle, preserving all the $t_P$. Lemma~\ref{local} gives semi-transitivity.
\end{proof}

\sect{Combining the equations}
\begin{proof}[Proof of Theorem~\ref{main}, completeness]
Suppose $G$ is not word-representable. It has $n\ge3$ vertices. List the polygons in $\pol$ as $P_0,\ldots,P_{p-1}$. Each vertex set gives at most one polygon, so $p\le 2^n$. By Lemma~\ref{realize} the equations have no common solution in the sets $I_P$. In particular $p\ge1$, since the empty system has a solution. We want a single equation with the same property. By the bound following \eqref{row}, the sum of the absolute values of the coefficients in each equation is at most $(n-1)^2$. Also $|t_P|\le n$ for every $P$. Put $B=n^3+1$ and form
\[
 L=\sum_{j=0}^{p-1} B^j R_{P_j}=\sum_{P\in\pol}\lambda_P[P].
\]
As each $R_P$ has zero boundary, so does $L$. If $L(t)=0$, then $R_{P_0}(t)$ is a multiple of $B$. But
\[
 |R_{P_j}(t)|\le n(n-1)^2<B \qquad(0\le j<p),
\]
so $R_{P_0}(t)=0$. Dividing the remaining sum by $B$ gives $R_{P_1}(t)=0$ in the same way, if $p>1$. Continuing, we get a solution of all the equations, a contradiction. For the coefficient of any one polygon we have
\[
 |\lambda_P|\le (n-1)^2\frac{B^p-1}{B-1}<B^p\le B^{2^n}.
\]

For each nonzero $\lambda_P$ use weight $m_P=|\lambda_P|$ and reverse the traversal if $\lambda_P<0$. An equal partition would assign signs to the $r_P$ entries for each such $P$. Take $t_P$ to be the sum of these signs if $\lambda_P>0$, and its negative otherwise. Then $t_P\in I_P$ and $\lambda_Pt_P$ is the signed sum of the entries contributed by $P$. Choose any $t_P\in I_P$ for the unused polygons. Adding over all $P$ would now give $L(t)=0$, a contradiction.

Since $\bd L=0$, each edge occurs equally often in both directions among the copies of the retained polygons. Pair the opposite occurrences and identify all corners naming the same vertex. Each polygon retains distinct corners and all prescriptions agree. Complete the other pairs as in $G$. This gives a member of $\F$ induced by the vertices of the retained polygons, within the stated bounds. The converse was proved in Section~\ref{orient}.
\end{proof}

Kenkireth, Sajith and Sasidharan \cite[Theorem~13]{kss} characterize the minimal forbidden induced subgraphs with a vertex adjacent to all the others. The construction in Section~1 makes no assumption on the degrees. It also gives graphs which are not minimal. The following corollary shows how to remove them.

\begin{cor}\label{generate}
The complete list of minimal forbidden induced subgraphs can be generated order by order by the polygon construction and induced-subgraph comparisons alone.
\end{cor}
\begin{proof}
There are no obstructions on fewer than three vertices. At order $n\ge3$ make all choices of polygons and weights within the bounds of Theorem~\ref{main}. There are only finitely many ways to pair the sides, identify corners and choose the remaining adjacencies. Keep one graph of order $n$ from each isomorphism class of that order. Every minimal obstruction occurs, since the theorem supplies a forbidden induced subgraph and minimality forces it to be the entire graph. Discard each graph containing a previously listed smaller obstruction as an induced subgraph. This removes exactly the nonminimal graphs, since each of them contains a smaller minimal obstruction.
\end{proof}

\newpage
\sect{The quotient by the quadrilaterals}\label{sec:quot}
By Lemma~\ref{local}, a chordless four-cycle or the perimeter of an induced diamond has imbalance zero in every semi-transitive orientation. Let $A$ be the group of integer circulations modulo the subgroup generated by these perimeters. Summing edge entries modulo two gives a homomorphism $\varepsilon:A\to\Z/2\Z$, since these perimeters have even length. Write $\overline P$ for the image of $P$ in $A$. By Lemma~\ref{realize}, $G$ is word-representable if and only if there is a homomorphism $f:A\to\Z$ with
\[
 f\bmod 2=\varepsilon,\qquad |f(\overline P)|\le r_P\quad(P\in\pol).
\]
Indeed, evaluating circulations in a semi-transitive orientation gives such a map. Its edge coefficients are odd and all quadrilateral perimeters above have zero imbalance. Conversely, $t_P=f(\overline P)$ has the prescribed parity and bounds, and every zero-boundary relation evaluates to zero.

\begin{cor}\label{rank}
Suppose $A$ has free rank at most one. If $\varepsilon=0$, the graph is word-representable. If $\varepsilon\ne0$, the graph is word-representable if and only if $\varepsilon$ vanishes on torsion, $A$ has free rank one, and the quotient map $\pi:A\to A/A_{\tors}\simeq\Z$ satisfies $|\pi(\overline P)|\le r_P$ for every $P\in\pol$.
\end{cor}
\begin{proof}
If $\varepsilon=0$, take $f=0$. Otherwise $f$ must be nonzero and vanish on the torsion subgroup, so $A/A_{\tors}$ has rank one. Then $f$ is an odd multiple of $\pi$, and the bounds on $f$ imply those on $\pi$. Under the stated conditions $\varepsilon$ induces the unique nonzero map from the infinite cyclic quotient to $\Z/2\Z$. Thus $\pi$ itself has the required reduction and bounds.
\end{proof}

\sect{Examples and enumeration}\label{examples}
In each graph below, twice the signed edge vector of the shaded triangle is a sum of signed quadrilateral perimeters of the kind used in Section~\ref{sec:quot}. The imbalance of the triangle would therefore be zero, whereas it is odd. In $A$ the triangle gives a torsion element of odd parity, irrespective of the rank of $A$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,line width=.66pt,draw=ink,line cap=round,line join=round,
 vertex/.style={circle,fill=white,draw=teal,inner sep=0pt,minimum size=14pt,font=\small\sffamily,text=ink},
 tri/.style={draw=teal,fill=teal!11,line width=1.35pt},
 desc/.style={font=\small\sffamily,text=ink}]
\begin{scope}[xshift=-3.5cm]
\coordinate (h) at (0,0);
\foreach \i in {0,...,4}{\coordinate (w\i) at ({90-72*\i}:1.6);}
\draw (w0)--(w1)--(w2)--(w3)--(w4)--cycle;
\foreach \i in {2,3,4}{\draw (h)--(w\i);}
\draw[tri] (h)--(w0)--(w1)--cycle;
\foreach \i in {0,...,4}{\node[vertex] at (w\i) {\i};}
\node[vertex] at (h) {$h$};
\node[desc] at (0,-2.14) {(a) The wheel $W_5$};
\end{scope}
\begin{scope}[xshift=3.5cm]
\coordinate (v0) at (0,1.60);
\coordinate (v1) at (0,.67);
\coordinate (v2) at (-1.42,-1.24);
\coordinate (v3) at (1.42,-1.24);
\coordinate (v4) at (-.84,-.03);
\coordinate (v5) at (.84,-.03);
\coordinate (v6) at (0,-1.54);
\draw (v0)--(v1)--(v4)--(v2)--(v6)--(v3)--(v5)--(v1);
\draw (v0) .. controls (-1.30,1.60) and (-1.88,.18) .. (v2);
\draw (v0) .. controls (1.30,1.60) and (1.88,.18) .. (v3);
\draw[tri] (v4)--(v5)--(v6)--cycle;
\foreach \i in {0,...,6}{\node[vertex] at (v\i) {\i};}
\node[desc] at (0,-2.14) {(b) The Mycielski graph $\mu(K_3)$};
\end{scope}
\end{tikzpicture}
\end{center}

\paragraph{Odd wheels.}
A wheel with odd rim of length $q\ge5$ is known to be non-word-representable \cite{survey,kp}. We give the gluing for all these wheels. Let $h$ be the hub and number the rim vertices modulo $q$ as in (a). Write $T_i=(h,i,i+1,h)$, viewed as a signed edge vector, and put $D_i=T_i+T_{i+1}$. The common spoke cancels and $D_i$ is the perimeter of an induced diamond. Since $q$ is odd, the alternating sum telescopes to
\[
 \sum_{i=0}^{q-1}(-1)^iD_i=2T_0.
\]
\newpage
\noindent Moving $2T_0$ to the left gives one triangle of weight $2$ and $q$ diamonds of weight $1$. Reverse the traversals with negative coefficients. Each edge now occurs equally often in both directions and $M=\{2\}$. Identifying corners with the same vertex name and making the remaining pairs nonadjacent gives the wheel.

Removing the hub leaves a cycle, and removing any rim vertex leaves a path joined to the hub. Either graph is three-colourable. Every three-colourable graph is word-representable \cite{hkp}, since orienting towards higher colours gives directed paths of length at most two and hence a semi-transitive orientation. Each such wheel is therefore a minimal obstruction. The wheels alone rule out any finite forbidden list.

\paragraph{The Mycielski graph of a triangle.}
In (b), vertices $1,2,3$ are adjacent to the pairs $45,46,56$, respectively, and $0$ is adjacent to $1,2,3$. Thus the graph is $\mu(K_3)$. Since $K_3$ is a comparability graph and is not bipartite, Hameed's result \cite{hameed} shows that $\mu(K_3)$ is not word-representable. Kitaev and Pyatkin \cite[Theorem~7]{myc} proved more generally that $\mu(G)$ is word-representable if and only if $G$ is bipartite.

Write $\langle i_1\cdots i_k\rangle$ for the signed edge vector of the cycle through the listed vertices in order and back to $i_1$. Then
\[
 2\langle456\rangle=\langle0142\rangle-\langle0153\rangle+\langle0263\rangle
 -\langle1465\rangle+\langle2456\rangle-\langle3546\rangle.
\]
Every edge outside the triangle cancels on the right, and each edge of the triangle occurs twice in its displayed direction. The first three terms are induced four-cycles. The last three are diamond perimeters with diagonals $45$, $46$ and $56$, respectively. Taking one triangle of weight 2 and the six quadrilaterals of weight 1 again gives $M=\{2\}$. Here no vertex is adjacent to all the others.

\paragraph{Graphs on at most seven vertices.}
We counted all nonempty simple graphs on at most seven vertices up to isomorphism, including disconnected graphs. The last row counts those non-word-representable graphs for which every single-vertex deletion is word-representable.

\begin{center}\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Order & 1 & 2 & 3 & 4 & 5 & 6 & 7\\ \midrule
All graphs & 1 & 2 & 4 & 11 & 34 & 156 & $1\,044$\\
Not word-representable & 0 & 0 & 0 & 0 & 0 & 1 & 26\\
Minimal obstructions & 0 & 0 & 0 & 0 & 0 & 1 & 10\\ \bottomrule
\end{tabular}
\end{center}

The only non-word-representable graph on six vertices is the wheel in (a). Of the 26 on seven vertices, 16 contain this wheel as an induced subgraph. One of the 16 is the disjoint union of the wheel and an isolated vertex. This accounts for the difference between 26 and the 25 connected graphs found by Chen, as reported by Kitaev \cite[Section~6.1]{survey}. Akg\"un, Gent, Kitaev and Zantema \cite[Table~2]{agkz} also found 25 connected graphs, ten of them minimal. For the corrected drawings of the 25 graphs see Kitaev and Zhong \cite[Figure~4]{kz}.

\paragraph{Verification.}
The proof of Theorem~\ref{main} does not use the enumeration. The accompanying project proves it for all finite simple graphs, using Lean 4.19.0 \cite{lean} and its standard library. The project also includes a proof of the characterization by semi-transitive orientations used in Section~\ref{orient}.

For the table, the project checks that the lists contain one graph of each isomorphism class. For each graph found to be word-representable it checks a witness. For each of the eleven minimal obstructions it checks a gluing, and for each of the other sixteen excluded graphs it checks an induced copy of the wheel. The declarations for the theorem and the table are \texttt{UP0511.theorem1\_full} and \texttt{UP0511.Census.throughSeven}, respectively.

\newpage
\noindent As a separate check, a Python program tests vertex orders. For each order it directs the edges from the earlier to the later vertex and tests whether the orientation is semi-transitive. This suffices since every acyclic orientation has a topological order. The program gives the same counts for all $1\,252$ classes and the same eleven minimal obstructions up to isomorphism.

\paragraph{Use of AI tools.}
The research, the programs and a draft of this paper were developed with the assistance of AI models. The main AI contributions to the proof came from \mbox{GPT-6.3 Astra}. The author is responsible for the content.

\paragraph{Data availability.}
The \href{https://zenodo.org/records/25618512}{accompanying archive} contains the Lean files, the eleven certificates, the Python program and the \LaTeX{} source. The README gives the commands for the checks.

\end{document}